\documentclass[11pt]{article}
\usepackage[a4paper,top=2.45cm,bottom=2.45cm,left=2.65cm,right=2.65cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!55!black,bookmarks=true,bookmarksnumbered=true,unicode=true]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\sgn}{\sigma}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cF}{\mathcal{F}}
\hypersetup{
  pdftitle={Bilu--Linial signing counterexamples of arbitrary girth in every degree},
  pdfauthor={Xidan Song},
  pdfinfo={
    AuthorAffiliation={School of Computer Science, Wuhan University},
    AuthorEmail={liuqingdamafen@whu.edu.cn},
    AuthorORCID={0000-0003-2612-6296}
  },
  pdfsubject={Graph signing, girth, and uniform spectral excess},
  pdfkeywords={Bilu--Linial conjecture, graph signing, girth, resolvent, Schur complement}
}

\title{\textbf{Bilu--Linial signing counterexamples\\of arbitrary girth in every degree}}
\author{Xidan Song\\[4pt]
\small School of Computer Science, Wuhan University\\[2pt]
\small Email: \href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}\\
\small ORCID: \href{https://orcid.org/0000-0003-2612-6296}{\texttt{0000-0003-2612-6296}}}
\date{December 10, 2026\\[3pt]\small Project DOI \href{https://doi.org/10.5281/zenodo.25046717}{\texttt{10.5281/zenodo.25046717}}}

\begin{document}
\maketitle

\begin{abstract}
We give quantitative bounds for Bilu--Linial signing obstructions of prescribed girth. For every $d,g\ge3$, the construction gives a connected simple $d$-regular graph on which every signing has norm at least $(2+c_d(d-1)^{-2g})\sqrt{d-1}$, with explicit $c_d$. For the odd-cycle seeds used here and in earlier work, we bound the first join index on both sides, compare the certified radius with an earlier analytic formula, and determine the limiting trade-off between tree depth and join depth at a prescribed radius. The first supercritical tree height is exact in degrees three and four. We also determine the limiting radius of this scalar seed test.

A graph-theoretic completion result gives exact orders. For a connected core of maximum degree at most $d$, girth at least $g$, and sufficiently large total degree deficiency $k$, we attain the least exterior order $t$ allowed by $dt\ge k$ and $dt\equiv k\pmod 2$ while preserving girth and inducedness. For the spectral cores, $d$ divides $k$. Connected covers of the resulting graph $F$ contain mutually nonadjacent copies of the core. Every signing of each cover has at least a $1/|V(F)|$ fraction of its eigenvalues outside the open interval bounded by the certified radius. An asymmetric cubic example, certified by rational arithmetic, uses fewer than five sixths as many vertices as Xu's cubic graph.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The signing problem}

Let $G=(V,E)$ be a finite simple graph and let $\sgn:E\to\{\pm1\}$ be an edge signing. Its signed adjacency matrix $A_\sgn$ has entries $\sgn(uv)$ on the edges and zero elsewhere. A signing corresponds to a $2$-lift of $G$, and the eigenvalues of $A_\sgn$ are the new eigenvalues of that lift. Bilu and Linial conjectured that every $d$-regular graph admits a signing satisfying
\[
\norm{A_\sgn}\le 2\sqrt{d-1},
\]
the two-sided Ramanujan threshold \citep{BL04,BL06}. For bipartite regular graphs this follows from the one-sided interlacing-families theorem of Marcus, Spielman, and Srivastava, combined with spectral symmetry \citep{MSS15}.

The general conjecture is now known to fail. \citet{Xu26} constructed a finite connected simple cubic graph for which every signing has norm greater than $2\sqrt2$. \citet{Bei26} subsequently constructed counterexamples in every degree $d\ge3$ and proved a universal upper bound $(1+\sqrt2)\sqrt{d-1}$ for signings of graphs of bounded maximum degree. Excluding short cycles is known to improve fourth-moment upper bounds under mixed-root conditions \citep{LZ26}. Odd-cycle constructions also rule out such a restoration at arbitrarily large prescribed girth \citep{Now26,Eri26}. We quantify their amplification, completion order and outlier density.

For a family $\cF$ of $d$-regular graphs, write
\[
\kappa(\cF):=\sup_{G\in\cF}\ \min_{\sgn}\frac{\norm{A_\sgn(G)}}{\sqrt{d-1}},
\qquad
\mu(G):=\min_{\sgn}\norm{A_\sgn(G)}.
\]
Let $\cG_{d,\ge g}$ be the family of finite connected simple $d$-regular graphs of girth at least $g$. Our main result establishes strict failure with a uniform quantitative lower bound across every degree and girth.

\begin{theorem}[Arbitrary girth and uniform excess in every degree]\label{thm:main}
For every $d\ge3$ and every $g\ge3$, write $q=d-1$. Then
\[
\kappa(\cG_{d,\ge g})-2\ge c_d\,(d-1)^{-2g}>0,
\]
where one may take $c_3=1/1351$ and $c_d=(q-1)^2(q-2)^2/(6q^6)$ for $d\ge4$. In particular, there is an $F\in\cG_{d,\ge g}$ such that $\norm{A_\sgn(F)}\ge(2+c_d(d-1)^{-2g})\sqrt{d-1}$ for every signing $\sgn$.
\end{theorem}

The certified radius for each fixed construction also yields a positive-density statement.

\begin{theorem}[Positive-density spectral failure]\label{thm:density}
For every $d\ge3$ and $g\ge3$ there are constants $c_{d,g},\delta_{d,g}>0$ (with $\delta_{d,g}\ge c_d(d-1)^{-2g+1/2}$) and infinitely many graphs $F\in\cG_{d,\ge g}$ such that, for every signing $\sgn$ of $F$,
\[
\#\left\{i:\ |\lambda_i(A_\sgn(F))|\ge 2\sqrt{d-1}+\delta_{d,g}\right\}
\ge c_{d,g}|V(F)|.
\]
\end{theorem}

\subsection{Quantitative results and relation to earlier work}

The cubic arbitrary-girth construction and a positive-density statement appear in the public release \citep{Now26}. For every degree, \citet[Theorems~1.1 and~1.2]{Eri26} gives the same odd-cycle seed surpluses, finite tree depths and an explicit excess at all odd cycle lengths $L$. At fixed $q=d-1$, that paper's surplus is $\Theta_d(q^{-L})$, its chosen tree depth is $\Theta_d(q^L)$, and the two terms in its excess formula are both $\Theta_d(q^{-2L})$. It also gives an explicit join bound of order $q^L$ and a construction with doubly exponential order in $L$.

Our rational radius exceeds the earlier analytic radius at each $(d,L)$ (Corollary~\ref{cor:comparison}). Proposition~\ref{prop:join-depth} and Corollary~\ref{cor:join-scale} bound the actual stopping index for our parameters from both sides. Proposition~\ref{prop:join-asymptotic} determines the leading cost of depth and joins. The order formula in Theorem~\ref{thm:order} uses a minimum-order regular extension of the chosen induced core. Its connected covers supply the mutually nonadjacent witnesses needed for Theorem~\ref{thm:density}. Proposition~\ref{prop:exact-radius} characterizes the largest radius attainable by the seed test as the root of an explicit equation. For example, Corollary~\ref{cor:scaled-radius} gives a lower limit of at least four for $M(d,L)^2(\kappa(\cG_{d,\ge L})-2)$ along odd $L$ at fixed degree, while the all-parameter radius of Theorem~\ref{thm:uniform-rate} gives limiting constant one in this normalization.

\section{The response calculus}\label{sec:calculus}

Throughout this section, $d\ge3$, $q=d-1$, and $r_d=2\sqrt q$. A \emph{pole} is a finite rooted graph whose root has degree $d-1$. The definitions below are algebraic; whenever they are applied to a signing, strict positive definiteness will be verified first.

\begin{definition}[Root responses]
Let $X$ be a rooted graph with root $o$, and suppose that a signing $\sgn$ and a radius $R>0$ satisfy $RI-\eps A_\sgn(X)\succ0$ for $\eps\in\{\pm1\}$. Define
\[
g_{\eps,R}(X,\sgn)=e_o^{\mathsf T}(RI-\eps A_\sgn(X))^{-1}e_o,
\qquad
s_R(X,\sgn)=g_{1,R}(X,\sgn)+g_{-1,R}(X,\sgn).
\]
Both responses are strictly positive.
\end{definition}

\begin{remark}[Switching]\label{rem:gauge}
For any diagonal matrix $D$ with diagonal entries in $\{\pm1\}$, the matrices $A_\sgn$ and $DA_\sgn D$ have the same spectrum, and a diagonal resolvent entry is unchanged by this similarity. Consequently, signs on any prescribed forest can be switched to $+1$ without changing root responses or spectral norms. We use this silently for the edges introduced by joins.
\end{remark}

\begin{lemma}[Schur complement at the root]\label{lem:schur}
Let the root $o$ of $X$ have neighbours $w_1,\dots,w_k$, and assume $RI-\eps A_\sgn(X)\succ0$. Put $D_\eps=RI-\eps A_\sgn(X-o)$. Then
\[
\frac1{g_{\eps,R}(X,\sgn)}
=R-\sum_{i,j=1}^k \sgn(ow_i)\sgn(ow_j)(D_\eps^{-1})_{w_iw_j}.
\]
In particular, if the neighbours lie in distinct components $Y_1,\dots,Y_k$ of $X-o$, then
\[
\frac1{g_{\eps,R}(X,\sgn)}
=R-\sum_{i=1}^k c_{\eps,R}(Y_i,\sgn),
\]
where $c_{\eps,R}(Y_i,\sgn)$ is the diagonal resolvent entry at $w_i$ in $Y_i$.
\end{lemma}

\begin{proof}
Order $o$ last and write
\[
RI-\eps A_\sgn(X)=
\begin{pmatrix}D_\eps&b_\eps\\b_\eps^{\mathsf T}&R\end{pmatrix}.
\]
The Schur complement at $o$ is $R-b_\eps^{\mathsf T}D_\eps^{-1}b_\eps$. Since $(b_\eps)_{w_i}=-\eps\sgn(ow_i)$ and $\eps^2=1$, expanding the quadratic form proves the first formula. In the disconnected case, $D_\eps$ is block diagonal and all off-diagonal neighbour terms vanish.
\end{proof}

\subsection{Joins and the centre budget}

For vertex-disjoint poles $X_1,\dots,X_{d-1}$, let $B(X_1,\dots,X_{d-1})$ be the pole obtained by adding a new root and joining it to all the old roots.

\begin{lemma}[Join]\label{lem:join}
Let $Z=B(X_1,\dots,X_{d-1})$, and suppose that a signing satisfies $RI-\eps A_\sgn(Z)\succ0$ for $\eps=\pm1$. Then
\[
g_{\eps,R}(Z)=\frac1{R-\sum_{i=1}^{d-1}g_{\eps,R}(X_i)}
\]
and
\[
s_R(Z)\ge \frac4{2R-\sum_{i=1}^{d-1}s_R(X_i)}.
\]
\end{lemma}

\begin{proof}
The first identity follows from Lemma~\ref{lem:schur}, after switching the new forest of join edges to positive signs. Both denominators are positive because the full matrices are positive definite. The inequality is the harmonic--arithmetic mean inequality $1/a+1/b\ge4/(a+b)$ applied to the two denominators.
\end{proof}

\begin{lemma}[Centre]\label{lem:centre}
Let $J$ be obtained by joining a new vertex $z$ to the roots of $d$ vertex-disjoint poles $X_1,\dots,X_d$. If a signing satisfies $\norm{A_\sgn(J)}<R$, then
\[
2R-\sum_{i=1}^d s_R(X_i)>0.
\]
\end{lemma}

\begin{proof}
The strict norm hypothesis gives $RI-\eps A_\sgn(J)\succ0$, and hence strict positive definiteness of every branch matrix. Eliminating all vertices except $z$ yields
\[
R-\sum_{i=1}^d g_{\eps,R}(X_i)>0
\qquad(\eps=\pm1).
\]
Adding the two inequalities proves the claim. The strict formulation avoids the singular Schur-complement case that can occur when only $\norm{A_\sgn(J)}\le R$ is assumed.
\end{proof}

\subsection{The scalar amplification map}\label{sec:amplification}

If all $d-1$ inputs to a join have the same response bound $s_j$, Lemma~\ref{lem:join} leads to
\[
s_{j+1}=T_R(s_j),
\qquad
T_R(s)=\frac{2}{R-\frac q2s}.
\]
For $R>r_d$, the fixed points of $T_R$ are
\[
s_\pm(R)=\frac{R\pm\sqrt{R^2-4q}}q,
\qquad s_-(R)<s_+(R).
\]
At $R=r_d$ they coalesce at $s_{\mathrm{tree}}=2/\sqrt q$. The point $s_+(R)$ is repelling: whenever $s_+(R)<s_j\le 2R/d$, the denominator satisfies
\[
R-\frac q2s_j\ge R-\frac{qR}{q+1}=\frac R d>0,
\]
so $s_j$ lies strictly below the pole $2R/q$ and $s_{j+1}=T_R(s_j)>s_j$. Since $T_R$ has no fixed point above $s_+(R)$, the iterates cannot stay bounded by $2R/d$. In particular, whenever $2R/d>s_+(R)$ and $s_0>s_+(R)$, there is a first integer $J\ge0$ such that
\[
s_J>2R/d,
\]
with every preceding denominator $R-\frac q2s_j$ ($0\le j<J$) strictly positive. For such a $J$, the centre budget in Lemma~\ref{lem:centre} is incompatible with $d$ branches all having response at least $s_J$.

At the critical radius itself, put $s_j=s_{\mathrm{tree}}(1+u_j)$. Then
\[
u_{j+1}=\frac{u_j}{1-u_j},
\qquad
\frac1{u_{j+1}}=\frac1{u_j}-1.
\]
This parabolic recursion explains the amplification mechanism, while our proof of Theorem~\ref{thm:main} works directly at an explicit $R_0>r_d$ so that every resolvent is strictly positive definite.

\section{Exact odd-cycle seeds}\label{sec:seeds}

\subsection{Cavity trees}

Let $T_h^{(q)}$ be the complete rooted $q$-ary tree of height $h$ (so $T_0^{(q)}$ is a single root vertex). Its cavity response at radius $R\ge r_d$ is
\[
t_0(R)=\frac1R,
\qquad
t_{k+1}(R)=\frac1{R-q\,t_k(R)}.
\]
By induction on $k$, since $R\ge 2\sqrt q$, every iterate satisfies $0<t_k(R)<1/\sqrt q$ and $R-q\,t_k(R)>\sqrt q>0$. Hence $RI-\eps A_\sgn(T_h^{(q)})\succ0$ for every $h\ge0$ and every signing, and $t_h(R)$ is the diagonal resolvent entry at the root independently of the signing. At $R=r_d$, writing $t_k(r_d)=(1-\eps_k)/\sqrt q$ gives $\eps_{k+1}=\eps_k/(1+\eps_k)$ with $\eps_0=1/2$, so
\[
t_h(r_d)=\frac{h+1}{(h+2)\sqrt q}
\to t_\infty=\frac1{\sqrt q}.
\]

\subsection{The cycle-through-root gadget}

\begin{definition}\label{def:Y}
For odd $L\ge3$ and $h\ge0$, let $Y_{L,h}^{(d)}$ be obtained from an $L$-cycle through the root $w$ by joining each of the other $L-1$ cycle vertices by an edge to the roots of $d-2$ disjoint copies of $T_h^{(q)}$, and joining $w$ by an edge to the roots of $d-3$ disjoint copies of $T_h^{(q)}$.
\end{definition}

Thus $Y_{L,h}^{(d)}$ is a pole: its root has degree $d-1$, every other cycle vertex has degree $d$, every internal tree vertex has degree $d$, and every leaf has degree $1$. Its girth is $L$.

For $R\ge r_d$, put
\[
a=R-(d-2)t_h(R).
\]
Since $t_h(R)<1/\sqrt q$ and $q=d-1\ge2$, we have
\[
a>2\sqrt q-\frac{q-1}{\sqrt q}=\sqrt q+\frac1{\sqrt q}\ge\frac3{\sqrt2}>2.
\]
Hence $\theta:=\operatorname{arcosh}(a/2)>0$ is real and strictly positive. Define
\[
\Lambda_{L-1}=\frac{\sinh((L-1)\theta)}{\sinh(L\theta)},
\qquad
\Xi_L=\frac{\sinh\theta}{\sinh(L\theta)},
\qquad
A_Y=R-(d-3)t_h(R)-2\Lambda_{L-1}.
\]
Equivalently, eliminating the $(L-1)$-vertex tridiagonal path $aI_{L-1}-P_+$ one vertex at a time gives the pure rational recurrence
\[
p_0=0,
\qquad
p_k=\frac1{a-p_{k-1}}
\quad(1\le k\le L-1),
\qquad
\Lambda_{L-1}=p_{L-1},
\qquad
\Xi_L=\prod_{k=1}^{L-1}p_k.
\]

\begin{lemma}[Well-posedness of seed responses]\label{lem:seed-pd}
For every $d\ge3$, every integer $L\ge3$, every $h\ge0$, every $R\ge r_d$, and every signing $\sgn$, the matrix $RI-\eps A_\sgn(Y_{L,h}^{(d)})$ is strictly positive definite for $\eps\in\{\pm1\}$, and
\[
\frac1{g_{\eps,R}(Y_{L,h}^{(d)},\sgn)}
=A_Y-2\Psi\eps^{L-2}\Xi_L>0,
\]
where $\Psi\in\{\pm1\}$ is the product of the signs around the cycle. In particular, when $L$ is odd,
\[
s_R(Y_{L,h}^{(d)})=\frac{2A_Y}{A_Y^2-4\Xi_L^2},
\]
independently of the signing.
\end{lemma}

\begin{proof}
Removing $w$ leaves $d-3$ isolated copies of $T_h^{(q)}$ together with a path on $L-1$ vertices, each joined to $d-2$ copies of $T_h^{(q)}$. We already verified $RI-\eps A_\sgn(T_h^{(q)})\succ0$. Eliminating the attached trees yields the $(L-1)\times(L-1)$ signed path block $aI_{L-1}-\eps P_\sgn$. Since $a>2$, this block is strictly diagonally dominant and hence strictly positive definite. By switching along the path and evaluating the standard tridiagonal inverse $(aI_{L-1}-P_+)^{-1}$, the final scalar Schur complement of $RI-\eps A_\sgn(Y_{L,h}^{(d)})$ at $w$ equals $A_Y-2\Psi\eps^{L-2}\Xi_L$.

To see that this scalar is strictly positive for all $L\ge3$, note that
\[
\Lambda_{L-1}+\Xi_L
=\frac{\sinh((L-1)\theta)+\sinh\theta}{\sinh(L\theta)}
=\frac{\cosh((L-2)\theta/2)}{\cosh(L\theta/2)}
=\cosh\theta-\sinh\theta\tanh(L\theta/2),
\]
which decreases strictly with $L$ because $\theta>0$. Its maximum for $L\ge3$ occurs at $L=3$, where $\cosh(\theta/2)/\cosh(3\theta/2)=1/(2\cosh\theta-1)=1/(a-1)$. Since $R-(d-3)t_h(R)=a+t_h(R)>a$, it follows that
\[
A_Y-2\Xi_L>a-\frac2{a-1}=\frac{(a-2)(a+1)}{a-1}>0.
\]
By Schur-complement inertia additivity, $RI-\eps A_\sgn(Y_{L,h}^{(d)})\succ0$, and Lemma~\ref{lem:schur} gives the response formula. When $L$ is odd, $\eps^{L-2}=\eps$, so summing over $\eps=\pm1$ cancels $\Psi$ and yields $2A_Y/(A_Y^2-4\Xi_L^2)$.
\end{proof}

For even $L$, the two signs of $\eps$ give the same response and the adversary may choose the cycle flux; we do not draw a classification conclusion for arbitrary rooted graphs from this special gadget.

\subsection{The infinite-tree limit for \texorpdfstring{$d\ge4$}{d >= 4}}

The following proposition replaces numerical asymptotics by an exact formula.

\begin{proposition}[Exact cycle-through-root margin]\label{prop:general-margin}
Let $q=d-1$ and let $s(Y_{L,\infty}^{(d)})=\lim_{h\to\infty}s_{r_d}(Y_{L,h}^{(d)})$. Then
\[
\frac{s(Y_{L,\infty}^{(d)})}{2/\sqrt q}
=1+\frac{2(q-1)(q-2)}{q^{L+2}-(q-2)^2}.
\]
In particular, the limit equals the tree value when $d=3$, and is strictly larger than the tree value for every $d\ge4$ and every odd $L\ge3$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:seed-pd}, $s_{r_d}(Y_{L,h}^{(d)})$ is well defined for every finite $h$. At $R=r_d$, as $h\to\infty$,
\[
a\to r_d-(d-2)t_\infty=\frac d{\sqrt q},
\qquad e^{-\theta}\to q^{-1/2}.
\]
Write $D_L=q^L-1$ and $N_L=q^{L+1}+q-2$. Direct evaluation of the hyperbolic functions gives
\[
\Lambda_{L-1}=\frac{\sqrt q\,(q^{L-1}-1)}{D_L},
\qquad
\Xi_L=\frac{q^{(L-1)/2}(q-1)}{D_L},
\qquad
A_Y=\frac{N_L}{\sqrt q\,D_L}.
\]
Substitution into $s=2A_Y/(A_Y^2-4\Xi_L^2)$ yields
\[
\frac{s(Y_{L,\infty}^{(d)})}{2/\sqrt q}
=\frac{qN_L}{qN_L-2(q-1)(q-2)}.
\]
Finally,
\[
qN_L-2(q-1)(q-2)=q^{L+2}-(q-2)^2,
\]
which proves the displayed formula. The numerator is zero for $q=2$ and positive for $q>2$.
\end{proof}

For fixed $d\ge4$, the proposition also gives the exact asymptotic
\[
u_0(L,d):=\frac{s(Y_{L,\infty}^{(d)})}{2/\sqrt q}-1
\sim \frac{2(q-1)(q-2)}{q^3}\,q^{-(L-1)}.
\]

\subsection{The cubic cycle-in-a-branch seed}

When $d=3$, Proposition~\ref{prop:general-margin} says that the cycle-through-root gadget is exactly critical in the tree-like limit. We therefore place the cycle one level lower.

\begin{definition}\label{def:X}
For odd $L\ge3$, let $X_{L,h}$ be the cubic pole obtained from a new root $o$ by joining it by edges to the root of $Y_{L,h}^{(3)}$ and to the root of one copy of $T_h^{(2)}$.
\end{definition}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick]
  \node[circle,draw,inner sep=1.5pt,fill=white] (w) at (0,0) {$w$};
  \node[draw,rounded corners,minimum width=1.4cm,minimum height=.52cm] (tw) at (0,1.15) {$T_h^{(q)}$};
  \draw (w)--(tw) node[midway,right,font=\footnotesize] {$\times(d-3)$};
  \node[circle,draw,inner sep=1.5pt] (x1) at (-1.45,-1.1) {};
  \node[circle,draw,inner sep=1.5pt] (x2) at (1.45,-1.1) {};
  \draw (w)--(x1); \draw (w)--(x2);
  \draw[dashed] (x1) to[bend right=45] (x2);
  \node[draw,rounded corners,minimum width=1.4cm,minimum height=.55cm] (t1) at (-1.45,-2.55) {$T_h^{(q)}$};
  \node[draw,rounded corners,minimum width=1.4cm,minimum height=.55cm] (t2) at (1.45,-2.55) {$T_h^{(q)}$};
  \draw (x1)--(t1) node[midway,left,font=\footnotesize] {$\times(d-2)$};
  \draw (x2)--(t2) node[midway,right,font=\footnotesize] {$\times(d-2)$};
  \node at (0,-3.35) {(a) $Y_{L,h}^{(d)}$: cycle through root $w$};

  \begin{scope}[xshift=7.3cm,yshift=-0.1cm]
    \node[circle,draw,inner sep=1.5pt,fill=white] (o) at (0,0) {$o$};
    \node[draw,rounded corners,minimum width=2.2cm,minimum height=.85cm] (Y) at (-1.35,-1.5) {$Y_{L,h}^{(3)}$};
    \node[draw,rounded corners,minimum width=1.5cm,minimum height=.85cm] (T) at (1.35,-1.5) {$T_h^{(2)}$};
    \draw (o)--(Y); \draw (o)--(T);
    \node at (0,-2.65) {(b) the cubic seed $X_{L,h}$};
  \end{scope}
\end{tikzpicture}
\caption{Schematic seed gadgets. In (a), the dashed arc is the path on $L-1$ vertices, each carrying $d-2$ cavity trees, while $w$ carries $d-3$ cavity trees. In (b), the odd cycle lies in a branch of the new root $o$.}
\label{fig:seeds}
\end{figure}

For any $R\ge r_3=2\sqrt2$, write $a=R-t_h(R)>3/\sqrt2$.
Here $A_Y=R-2\Lambda_{L-1}$, and Lemma~\ref{lem:seed-pd} gives
$\Lambda_{L-1}+\Xi_L\le1/(a-1)<1$. Consequently
\[
 A_Y-2\Xi_L>R-2\ge2\sqrt2-2>\tfrac12,\qquad
 a-\frac1{A_Y-2\Xi_L}>a-2>0.
\]
Thus $RI-\eps A_\sgn(X_{L,h})\succ0$ for every $R\ge 2\sqrt2$, $h\ge0$, and signing $\sgn$. Since the two neighbours of $o$ lie in distinct components of $X_{L,h}-o$, Lemma~\ref{lem:schur} gives
\[
\frac1{g_{\eps,R}(X_{L,h})}
=a-\frac1{A_Y-2\Psi\eps\Xi_L},
\]
and consequently
\[
s_R(X_{L,h})=
\frac1{a-1/(A_Y-2\Xi_L)}
+\frac1{a-1/(A_Y+2\Xi_L)},
\]
independently of the signing. At $R=2\sqrt2$, in the limit $h\to\infty$,
\[
a=\frac3{\sqrt2},
\qquad
A_Y=\sqrt2\,\frac{2^L}{2^L-1},
\qquad
\Xi_L=\frac{2^{(L-1)/2}}{2^L-1},
\]
and direct substitution gives
\[
\boxed{\frac{s^\ast(L,\infty)}{\sqrt2}
=1+\frac1{2^{L+2}-1}.}
\]

\subsection{Explicit supercritical tree depths}

Write $S_{L,h}=X_{L,h}$ for $d=3$ and $S_{L,h}=Y_{L,h}^{(d)}$ for $d\ge4$. The critical cavity formula gives the following sufficient height. Appendix~\ref{app:depth} bounds the distance from this height to the first supercritical height.

\begin{proposition}[Explicit supercritical tree depth]\label{prop:explicit-depth}
Let $d\ge3$, write $q=d-1$, and let $L\ge3$ be odd. Define
\[
H(d,L):=
\begin{cases}
2^{L+2}+2L-2,&d=3,\\[4pt]
\left\lceil\dfrac{q^{L+2}}{2(q-1)(q-2)}\right\rceil+2L-2,&d\ge4.
\end{cases}
\]
Then for every integer $h\ge H(d,L)$, the seed $S_{L,h}$ satisfies $s_{r_d}(S_{L,h})>2/\sqrt q$.
\end{proposition}

\begin{proof}
At $R=r_d=2\sqrt q$, write $t_h(r_d)=(1-\eps_h)/\sqrt q$ with $\eps_h=1/(h+2)$. Put $w=e^\theta=\sqrt q\,(1+\tau)$ with $\tau>0$, so that $a=r_d-(q-1)t_h(r_d)=w+w^{-1}$. Solving for $\eps_h$ gives
\[
\frac1{h+2}=\eps_h=\tau\left(1+\frac\tau{(q-1)(1+\tau)}\right)>\tau.
\]
Expressing $\Lambda_{L-1}=w(w^{2L-2}-1)/(w^{2L}-1)$ and $\Xi_L=w^{L-1}(w^2-1)/(w^{2L}-1)$ in terms of $V^2:=w^{2L}=q^L(1+\tau)^{2L}$, clearing positive denominators shows that $s_{r_d}(S_{L,h})>2/\sqrt q$ is equivalent to $V^2\mathcal{A}(\tau)<\mathcal{B}(\tau)$, where:
\begin{itemize}
\item for $d=3$, $\mathcal{A}(\tau)=\tau(4\tau^2+5\tau+2)(4\tau^3+9\tau^2+8\tau+2)$ and $\mathcal{B}(\tau)=(\tau+1)^2(2\tau+1)(2\tau^2+\tau+1)(4\tau^3+8\tau^2+7\tau+1)$, which satisfy
\[
4\tau\,\mathcal{B}(\tau)-\mathcal{A}(\tau)
=64\tau^9+320\tau^8+736\tau^7+992\tau^6+844\tau^5+459\tau^4+150\tau^3+22\tau^2>0;
\]
\item for $d\ge4$, writing $q=k+3$ ($k\ge0$), $\mathcal{A}(\tau)=q^2\tau((q-2)\tau+q-1)((q-2)\tau^2+2(q-1)\tau+q-1)$ and $\mathcal{B}(\tau)=(q\tau+q-1)(q\tau+2q-2)(q^2(1+\tau)^2-2q\tau-3q+2)$, for which $q^2\tau\,\mathcal{B}(\tau)-2(q-1)(q-2)\mathcal{A}(\tau)$ expands as a polynomial in $\tau$ and $k$ with positive integer coefficients:
\begin{align*}
&\tau^5(k+3)^6
+\tau^4(3k^6+63k^5+504k^4+2038k^3+4475k^2+5115k+2394)\\
&\quad+\tau^3(3k^6+71k^5+592k^4+2406k^3+5187k^2+5715k+2538)\\
&\quad+\tau^2(k^6+26k^5+220k^4+882k^3+1847k^2+1956k+828)>0.
\end{align*}
\end{itemize}
For clarity, with $P=A_Y^2-4\Xi_L^2$, the two numerators testing the strict inequality after clearing the positive response denominators are
\begin{align*}
2aP-2A_Y-\sqrt2(a^2P-2aA_Y+1)
 &=\frac{\sqrt2(\mathcal B-V^2\mathcal A)}{(V^2-1)(1+\tau)^4}
 &&(q=2),\\
4\Xi_L^2-A_Y(A_Y-\sqrt q)
 &=\frac{\mathcal B-V^2\mathcal A}{q(V^2-1)(q-1)^2(1+\tau)^2}
 &&(q\ge3).
\end{align*}
Setting $M_0=2^{L+2}$ for $d=3$ and $M_0=q^{L+2}/(2(q-1)(q-2))$ for $d\ge4$, it therefore suffices that $M_0\tau(1+\tau)^{2L}\le1$. Whenever $h\ge H(d,L)$, we have $\tau<(h+2)^{-1}\le(M_0+2L)^{-1}<(2L)^{-1}$. Applying the strict arithmetic--geometric mean inequality to $2L$ copies of $1+\tau$ and one copy of $1-2L\tau$ (whose sum is $2L+1$) gives $(1+\tau)^{2L}(1-2L\tau)<1$, and hence
\[
M_0\tau(1+\tau)^{2L}<\frac{M_0\tau}{1-2L\tau}<\frac{M_0/(M_0+2L)}{1-2L/(M_0+2L)}=1.\qedhere
\]
\end{proof}

\section{Minimum-order regular completion at prescribed girth}\label{sec:completion}

The minimum order of a regular graph containing a prescribed induced subgraph was studied by \citet{EK63}. In particular, if the original vertices lack a total of $k$ incidences, at least $k/d$ exterior vertices are required. A coloured-host construction gives a general way to retain girth \citep[Lemma~6]{PS21}. The following switching argument attains the capacity and parity bounds simultaneously when the total deficiency is large. We regard forests as having infinite girth.

\begin{lemma}[A minimum-order induced completion]\label{lem:min-completion}
Let $d\ge3$, $\ell\ge3$, $q=d-1$, and put
\[
 B=1+d\sum_{i=0}^{\ell-3}q^i .
\]
Let $G$ be finite, connected and simple, with girth at least $\ell$ and maximum
degree at most $d$. Suppose its total deficiency
$k=\sum_{v\in V(G)}(d-\deg_G(v))$ exceeds $3dB$.
Let $t$ be the least integer with $dt\ge k$ and $dt\equiv k\pmod2$.
Then $G$ has a connected simple $d$-regular induced extension $F$ of
girth at least $\ell$ and order $|V(G)|+t$, minimum among all $d$-regular
induced extensions of $G$. For every $N\ge1$ there is a connected
$N$-sheeted cover of $F$ in which the preimage of $G$ induces the
disjoint union of $N$ copies of $G$.
\end{lemma}

\begin{proof}
Since $k=d|V(G)|-2|E(G)|$, $t$ exists and is either
$\lceil k/d\rceil$ or $\lceil k/d\rceil+1$. Thus $r=dt-k$ is even,
$0\le r<2d$, and $t\ge k/d>3B>2d$. On a disjoint set $W$ of $t$ new
vertices place a matching with $r/2$ edges. Both $V(G)$ and $W$ now
have $k$ available incidences. Construct a set $E$ of edges between
them that preserves simplicity, maximum degree at most $d$ and girth
at least $\ell$.

While $|E|<k$, choose a deficient $x\in V(G)$. If a deficient vertex
of $W$ has distance greater than $\ell-2$ from $x$ (including infinite
distance), join it to $x$. Otherwise all deficient vertices of $W$ lie
in the ball of radius $\ell-2$ about $x$, of size at most $B$.
Hence $k-|E|\le dB$ and $|E|>2dB$. Choose any deficient $y\in W$.
At most $2dB$ edges of $E$ meet the union of the balls of radius
$\ell-2$ about $x$ and $y$. Choose $ab\in E$ outside this union, with
$a\in V(G)$ and $b\in W$.
Delete $ab$ and insert $xb,ay$.
The degree bound and simplicity are preserved. A cycle with exactly one
new edge needs at least $\ell-1$ old edges by the distance condition.
A cycle with both new edges, after deleting them, contains either an old
path from $a$ to $b$ or an old path from $x$ to $a$. The former has length
at least $\ell-1$ by the original girth after deleting $ab$, and the
latter by the choice of $a$. Each iteration therefore increases $|E|$
by one and preserves all required properties.

At termination every vertex of $W$ has at least $d-1$ neighbours in
$V(G)$, so $F$ is connected. In any $d$-regular induced extension,
exactly $k$ edges leave $G$. If the exterior has $t'$ vertices and $e'$
edges, $dt'=k+2e'$, proving minimality.

Choose a spanning tree consisting of a spanning tree of $G$ and one
edge to each vertex of $W$. Fix an edge between the parts outside this
tree, which exists since each vertex of $W$ has at least two such edges.
Assign an $N$-cycle as its voltage in one orientation, the inverse in
the other, and the identity to every other edge. The lifted tree connects
each sheet, and the distinguished edge connects successive sheets
cyclically. A simple cycle in a cover projects to a closed walk without
immediate reversals, so the girth cannot decrease. All edges of $G$ carry
the identity and all remaining edges meet $W$, which proves the last
assertion.
\end{proof}

\section{Construction and proof of the main theorems}\label{sec:main}

\subsection{The obstruction core}\label{sec:core}

Fix $d\ge3$ and a target girth $g\ge3$. Let $L\in\{g,g+1\}$ be the smallest odd integer with $L\ge g$. Suppose $h\ge0$ and $R_0>r_d$ are chosen so that
\[
s_0:=s_{R_0}(S_{L,h})>s_+(R_0),
\qquad
\frac{2R_0}{d}>s_+(R_0).
\]
(Existence of such $(h,R_0)$ already follows from Proposition~\ref{prop:explicit-depth} and continuity of $R\mapsto s_R(S_{L,h})$ on $[r_d,\infty)$; an explicit quantitative choice is given in Theorem~\ref{thm:uniform-rate} below.) Set $Q_0=S_{L,h}$ and, recursively, let $Q_{j+1}$ be the join of $d-1$ disjoint copies of $Q_j$. Iterate the scalar recursion $s_{j+1}=T_{R_0}(s_j)$ from Section~\ref{sec:amplification}, and stop at the first $J$ for which $s_J>2R_0/d$.

The \emph{core} $\cJ$ is obtained by joining a new centre to the roots of $d$ disjoint copies of $Q_J$. Every non-leaf vertex of $\cJ$ has degree $d$, every leaf has degree $1$, and $\cJ$ is connected of girth $L$. Write $b=L$, $u=L+1$ for $d=3$, and $b=(d-2)L-1$, $u=L$ for $d\ge4$. Each seed contains $u$ vertices outside its $b$ cavity trees. Each cavity tree has $q^h$ leaves. The total deficiency of the core is therefore
\[
 k=d\,b\,q^{J+h+1}.
\]
For $h\ge L+1$, this is greater than $3dB$ in Lemma~\ref{lem:min-completion} with $\ell=L$. Indeed, $B=(d q^{L-2}-2)/(q-1)$ and $q^4\ge16>3d/(q-1)$. All heights in Theorem~\ref{thm:uniform-rate} meet this condition.

\begin{proposition}[Uniform radius for the core]\label{prop:core-radius}
With the notation above, every signing $\sgn$ of $\cJ$ satisfies
\[
\norm{A_\sgn(\cJ)}\ge R_0>r_d.
\]
\end{proposition}

\begin{proof}
Suppose instead that $\norm{A_\sgn(\cJ)}<R_0$ for some signing. Every copy of $Q_j$ inside $\cJ$ is an induced subgraph, so its signed norm is also strictly below $R_0$. Thus all matrices $R_0I-\eps A_\sgn$ on these copies are positive definite and all responses at radius $R_0$ exist.

The seed response is independent of the signing and equals $s_0$. Inductively, if every copy $Q_j^{(i)}$ ($1\le i\le d-1$) entering a copy of $Q_{j+1}$ satisfies $s_{R_0}(Q_j^{(i)},\sgn)\ge s_j$, then positive definiteness on $Q_{j+1}$ forces $2R_0-\sum_{i=1}^{d-1}s_{R_0}(Q_j^{(i)},\sgn)>0$, so Lemma~\ref{lem:join} gives
\[
s_{R_0}(Q_{j+1},\sgn)
\ge\frac4{2R_0-\sum_{i=1}^{d-1}s_{R_0}(Q_j^{(i)},\sgn)}
\ge\frac4{2R_0-(d-1)s_j}
=T_{R_0}(s_j)=s_{j+1}.
\]
Hence $s_{R_0}(Q_j,\sgn)\ge s_j$ for all $0\le j\le J$. Consequently every one of the $d$ branches at the centre has response at least $s_J>2R_0/d$, and their total response exceeds $2R_0$. This contradicts Lemma~\ref{lem:centre}. Therefore $\norm{A_\sgn(\cJ)}\ge R_0$.
\end{proof}

\subsection{Uniform exponential lower bound on the radius excess}\label{sec:uniform-rate}

We now choose $(h,R_0)$ explicitly and establish the uniform lower bound of Theorem~\ref{thm:main}.

\begin{lemma}[Finite-depth comparison with an explicit cycle response]
\label{lem:finite-cycle-comparison}
Let $R\ge r_d$, $t=t_h(R)$, $a=R-(q-1)t=w+w^{-1}$ with $w>1$,
$Q=w^2$ and $y=Q^{-L}$. Set $m=2$ for the cubic branch seed and $m=1$
for the cycle-root seed in degrees $d\ge4$. Define
\[
 B_m(Q)=(1-2/Q^m)^2,\qquad
 C_m(Q)=\frac{2(Q-1)(Q^m-2)}{Q^{2m}}.
\]
Then $w>\sqrt q$ and the normalized seed response satisfies
\[
 x:=\frac{\sqrt q}{2}s_R(S_{L,h})\ge
 \frac{\sqrt q}{w}\left(1+\frac{C_m(Q)y}{1-B_m(Q)y}\right).
\]
At infinite cavity depth and $R=\sqrt q\,(\rho+\rho^{-1})$ with
$\rho\ge1$, this formula is an equality with $w=\sqrt q\,\rho$.
\end{lemma}
\begin{proof}
The cavity recurrence increases from $t_0=1/R$ toward its smaller fixed
point $t_*=2/(R+\sqrt{R^2-4q})$, with $t<t_*$ at every finite depth.
Indeed the map $t\mapsto(R-qt)^{-1}$ is increasing below $t_*$ and
exceeds $t$ there, since $1-Rt+qt^2>0$. Thus $t+1/t>a$ and
$t<1/w$, as $z+z^{-1}$ decreases on $(0,1)$. Also
$a>(q+1)/\sqrt q$, whence $w>\sqrt q$. At infinite depth
$t=t_*=1/(\sqrt q\,\rho)$, $w=\sqrt q\,\rho$ and $t=1/w$.

The cycle-root denominator uses $A_Y=a+t-2\Lambda_{L-1}$. Replacing
$t$ by $1/w$ in this expression while holding $a$ fixed raises both
positive flux denominators, so their reciprocal responses decrease.
For the cubic seed the outer-root response $(a-g)^{-1}$ is increasing
in the inner response $g$ throughout the interval in question by strict
positivity of the actual seed Schur complement.
For the comparison denominators use
\[
 \Lambda_{L-1}=w^{-1}-(w-w^{-1})\frac{y}{1-y},\qquad
 \Xi_L=(w-w^{-1})\frac{\sqrt y}{1-y}.
\]
On indexing the two fluxes suitably, the two comparison responses at
the cycle root, multiplied by $w$, are
$v_\pm=(1\pm\sqrt y)/(1\pm(2/Q-1)\sqrt y)$.
The extra cubic root sends $v$ to $(1+(1-v)/Q)^{-1}$, giving
$(1\pm(2/Q-1)\sqrt y)/(1\pm(2/Q^2-1)\sqrt y)$.
Averaging the two fractions in either case gives
$1+C_m(Q)y/(1-B_m(Q)y)$; here $0\le B_m(Q)<1$ and $0<y<1$.
At infinite depth $t=1/w$, so the comparison is exact.
\end{proof}

\begin{theorem}[Uniform exponential excess rate]\label{thm:uniform-rate}
For every integer $d\ge3$ and every integer $g\ge3$, write $q=d-1$ and let $L\in\{g,g+1\}$ be the smallest odd integer with $L\ge g$. Set
\[
M(d,L):=
\begin{cases}
2^{L+4},&d=3,\\[4pt]
\dfrac{2q^{L+2}}{(q-1)(q-2)},&d\ge4.
\end{cases}
\]
Choosing the explicit radius parameter $\alpha=(M(d,L)+6L)^{-1}$, radius $R_0=\sqrt q\,(1+\alpha+(1+\alpha)^{-1})$, and finite tree depth $h=\lceil 2/(3\alpha)\rceil=\lceil\tfrac23 M(d,L)\rceil+4L$, the resulting regular graph $F\in\cG_{d,\ge g}$ satisfies $\norm{A_\sgn(F)}\ge R_0$ for every signing $\sgn$, and hence
\[
\kappa(\cG_{d,\ge g})-2
\ge\frac1{(M(d,L)+6L)(M(d,L)+6L+1)}
\ge c_d\,(d-1)^{-2g},
\]
where one may take $c_3=1/1351$ and $c_d=(q-1)^2(q-2)^2/(6q^6)$ for $d\ge4$.
\end{theorem}
\begin{proof}
Write $M=M(d,L)$ and $\rho=1+\alpha$. Since $M\ge128$ and $L\ge3$,
$\alpha\le1/146$ and $\rho^2<2\le q$. The normalized repelling fixed
point is $\rho$. The normalized centre target
$b=q(\rho+\rho^{-1})/(q+1)$ exceeds it because $q>\rho^2$.
Write $u=1-\sqrt q\,t_h(R_0)$. Solving the cavity recurrence gives
\[
 \sqrt q\, t_h(R_0)=\rho^{-1}
 \left(1-\frac1{\sum_{i=0}^{h+1}\rho^{2i}}\right).
\]
Bernoulli's inequality and $h\ge2/(3\alpha)$ imply
\[
 \sum_{i=0}^{h+1}\rho^{2i}\ge(h+2)(1+(h+1)\alpha)
 >\frac{2}{3\alpha}\cdot\frac53>\frac1\alpha,
 \qquad u<\frac{2\alpha}{1+\alpha}.
\]
Let $w$ be as in Lemma~\ref{lem:finite-cycle-comparison} and put
$w_2=\sqrt q(1+2\alpha)$. Then
\[
 \sqrt q\,(w+w^{-1})-(q+1)
 =\frac{q\alpha^2}{1+\alpha}+(q-1)u
 <2(q-1)\alpha
 \le\sqrt q\,(w_2+w_2^{-1})-(q+1),
\]
where $q\le 2(q-1)$ in the strict inequality. Hence $w<w_2$.
For $q\ge3$, $C_1(Q)=2(1-1/Q)(1-2/Q)\ge C_1(q)$.
For $q=2$, write $Q=2+v$; here $0<v<1$ since $Q<2(1+2\alpha)^2<3$.
The identity
$4Q^4(C_2(Q)-C_2(2))=v(16+16v-v^3)>0$
gives the same comparison. In both cases $C_m(q)q^{-L}=4/M$.
The arithmetic--geometric mean inequality on $2L$ copies of
$1+2\alpha$ and one copy of $1-4L\alpha$ yields
$(1+2\alpha)^{-2L}>1-4L\alpha>1-6L\alpha=M\alpha$.
It follows from the finite-depth comparison that
\[
 x_0>\frac{1+(4/M)(1+2\alpha)^{-2L}}{1+2\alpha}
 >\frac{1+4\alpha}{1+2\alpha}
 =\rho+\frac{1-2\alpha}{1+2\alpha}\alpha
 >\rho+\frac23\alpha.
\]
Proposition~\ref{prop:core-radius} and Lemma~\ref{lem:min-completion}
therefore supply $F$ of girth at least $L$ with signed norm at least
$R_0$. Its normalized excess is at least $\alpha^2/(1+\alpha)$.
For completeness, $(6L+1)/M$ decreases with $L$, and at $L=3$ one has
$M=128$ for $q=2$ and $M\ge243$ for $q\ge3$ (substitute $q=3,4$
and use $M>2q^3$ for $q\ge5$). Thus, using $L\le g+1$, for $q=2$
we have $M+6L+1\le(147/128)M\le(147/4)2^g$, while for $q\ge3$
\[
 M+6L+1\le(262/243)M
 <\frac{16}{7}\frac{q^3}{(q-1)(q-2)}q^g.
\]
The claimed constants follow from $(147/4)^2<1351$ and $(16/7)^2<6$. This also proves Theorem~\ref{thm:main}.
\end{proof}

\subsection{Comparison and join count}

\begin{corollary}[Comparison of analytic radii]\label{cor:comparison}
Fix $d\ge3$ and an odd $L\ge3$. Let $E_{d,L}=1/((M+6L)(M+6L+1))$, where $M=M(d,L)$, and let $\varepsilon^{\rm E}_{d,L}$ denote the spectral excess in \citet[Theorem~1.2]{Eri26}. Then
\[
E_{d,L}>\varepsilon^{\rm E}_{d,L}/\sqrt q,
\qquad
\liminf_{\substack{L\to\infty\\L\text{ odd}}}
\frac{E_{d,L}}{\varepsilon^{\rm E}_{d,L}/\sqrt q}\ge\frac{45}{32}.
\]
\end{corollary}
\begin{proof}
Write $D=\sqrt q\,\delta_\infty(d,L)$ for the normalized limiting seed surplus in \citet[Theorem~1.1]{Eri26}. The second term in the minimum defining $\varepsilon^{\rm E}_{d,L}$ gives $\varepsilon^{\rm E}_{d,L}/\sqrt q\le D^2/90$. The exact seed formula gives $MD=8/(1-b)$, where $b=2^{-(L+2)}$ in the cubic case and $b=(q-2)^2/q^{L+2}$ for $q\ge3$. For $q=2$, $(6L+1)/M\le19/128$ and $b\le1/32$, so $D(M+6L+1)\le294/31<\sqrt{90}$. For $q\ge3$, $(6L+1)/M\le19/243$ by the estimate in Theorem~\ref{thm:uniform-rate}, and $b<q^{-L}\le1/27$. Hence $D(M+6L+1)\le8(262/243)(27/26)<9$. In both cases $E_{d,L}>D^2/90$. Finally, for fixed $d$, $b\to0$ and $L/M\to0$, so $E_{d,L}/(D^2/90)\to90/64=45/32$.
\end{proof}

\begin{proposition}[Uniform join depth]\label{prop:join-depth}
With the parameters of Theorem~\ref{thm:uniform-rate}, the first scalar
crossing satisfies
\[
 J\le\left\lceil\frac{\log 4}{2\log(1+\alpha)}\right\rceil,
 \qquad J\le K:=\lceil\alpha^{-1}\rceil.
\]
\end{proposition}
\begin{proof}
In the coordinates $x_j=\sqrt q\,s_j/2$, the join map is
$f(x)=1/(\rho+\rho^{-1}-x)$. Above its larger fixed point $\rho$ the
increasing function $z(x)=(x-\rho)/(x-\rho^{-1})$ lies in $(0,1)$.
The gap $x_0-\rho>2\alpha/3$ and $\rho-\rho^{-1}<2\alpha$ give
$z(x_0)>1/4$. The target $b=q(\rho+\rho^{-1})/(q+1)$ lies strictly
between $\rho$ and the pole $\rho+\rho^{-1}$. Up to the first crossing
all denominators are positive, and $z(f(x))=\rho^2 z(x)$ by substitution.
If no crossing had occurred by an index $j$ with $\rho^{2j}\ge4$,
then $z(x_j)=\rho^{2j}z(x_0)>1$, a contradiction. This proves the first
bound. The second follows from $(1+\alpha)^K\ge1+K\alpha\ge2$.
\end{proof}

\begin{corollary}[Scale of the scalar stopping index]\label{cor:join-scale}
For the prescribed seed, depth and radius of Theorem~\ref{thm:uniform-rate},
\[
 \frac1{8\alpha}<J\le\lceil\alpha^{-1}\rceil.
\]
\end{corollary}
\begin{proof}
For a fixed finite seed, raising the radius decreases each positive-definite
inverse in the Loewner order. At $r_d$, raising the tree depth increases
$t_h(r_d)$, so the reduced seed matrices decrease and the root
responses increase. Hence $x_0$ is at most the normalized infinite-depth
critical response $1+p$. The exact margins in Section~\ref{sec:seeds} give
$p=4/(M-b_0)$, where $b_0=4$ for $q=2$ and $b_0=2(q-2)/(q-1)<2$ for
$q\ge3$. At $L=3$ one has $M\ge128$: for $q=3$ it is $243$, and
for $q\ge4$ it exceeds $2q^3$. Each unit increase in $L$ multiplies $M$
by $q\ge2$, so induction gives $M\ge24L+20$ for $L\ge3$. Consequently
$p\le5/(M+6L)=5\alpha$. In the coordinates of
Proposition~\ref{prop:join-depth}, $x_0-\rho\le4\alpha$ and
$\rho-\rho^{-1}>7\alpha/4$, whence $z(x_0)\le16/23<7/10$.
For the centre target $b$,
\[
 z(b)=\frac{q-\rho^2}{q\rho^2-1}
 =1-\frac{(q+1)(\rho^2-1)}{q\rho^2-1}
 >1-7\alpha>\frac{14}{15},
\]
using $(q+1)/(q\rho^2-1)<(q+1)/(q-1)\le3$ and $\alpha\le1/146$.
At the first crossing $z(x_J)>z(b)$, so
$\rho^{2J}=z(x_J)/z(x_0)>4/3$. If $J\le1/(8\alpha)$, the arithmetic
and geometric mean inequality on $2J$ copies of $1+\alpha$ and one copy
of $1-2J\alpha$ gives $\rho^{2J}\le(1-2J\alpha)^{-1}\le4/3$,
a contradiction. The upper bound is Proposition~\ref{prop:join-depth}.
\end{proof}

\subsection{Order and outlier density}

\begin{theorem}[Explicit order]\label{thm:order}
Use the parameters of Theorem~\ref{thm:uniform-rate}, and let $b,u$ be the seed counts from Section~\ref{sec:core}. Define
\begin{align*}
 S&=u+b\frac{q^{h+1}-1}{q-1},\\
 n(j)&=1+d\left(q^j S+\frac{q^j-1}{q-1}\right)+bq^{j+h+1}.
\end{align*}
There is a connected simple $d$-regular obstruction $F$ of girth $L$ with $|V(F)|=n(J)\le n(\lceil M(d,L)+6L\rceil)$. The order $n(J)$ is minimum among regular graphs containing this particular core as an induced subgraph. For fixed $d$ the displayed upper bound is $\exp(O_d(q^g))$.
\end{theorem}
\begin{proof}
A cavity tree has $(q^{h+1}-1)/(q-1)$ vertices, so $S$ counts the seed. The $j$th joined pole contains $q^j$ seeds and $(q^j-1)/(q-1)$ new vertices. The centre joins $d$ such poles. Its core has $m=1+d(q^J S+(q^J-1)/(q-1))$ vertices and deficiency $k=d bq^{J+h+1}$. Lemma~\ref{lem:min-completion} completes it with $k/d$ additional vertices. The induced seed cycle ensures girth exactly $L$, and principal-submatrix interlacing preserves the signed norm bound of Proposition~\ref{prop:core-radius}. The explicit bound follows from Proposition~\ref{prop:join-depth}, since $n(j)$ increases with $j$. Finally, $L\le g+1$ and $h,J=O_d(q^L)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
Let $F_N$ be the connected $N$-sheeted cover of $F$ supplied by Lemma~\ref{lem:min-completion}. Its order is $Nn(J)$. The preimage of the core induces $N$ disjoint copies with no edges between distinct copies. The restriction of any signed adjacency matrix to those vertices is therefore a block diagonal principal submatrix. Each block has an eigenvalue in $(-\infty,-R_0]\cup[R_0,\infty)$ by Proposition~\ref{prop:core-radius}. Apply Cauchy interlacing separately to the positive and negative tails and add their counts. At least $N$ eigenvalues of the full signed matrix lie in their union. Thus we can take
\[
 \delta_{d,g}=R_0-2\sqrt q\ge c_d q^{-2g+1/2},\qquad
 c_{d,g}=\frac1{n(J)}\ge\frac1{n(\lceil M(d,L)+6L\rceil)} .
\]
The increasing orders give infinitely many different graphs.
\end{proof}

\section{Finite-parameter interval certificates}\label{sec:cert}

Theorem~\ref{thm:uniform-rate} is completely analytic. The interval certificates in this section optimize explicit choices of $(L,h,R_0,J)$ for small parameters, verifying concrete join counts $J$ without conservative analytic slack.

For each $(d,L,h)$, bisection locates a certified radius $R_{\mathrm{cert}}>r_d$ at which the seed remains supercritical, and sets $R_0=r_d+\frac1{10}(R_{\mathrm{cert}}-r_d)$ to balance radius excess against join depth $J$. Rigorous 80-digit decimal interval arithmetic verifies:
\begin{itemize}
\item[(C1)] the seed response at $R_0$ lies strictly above $s_+(R_0)$;
\item[(C2)] the scalar join recursion reaches $2R_0/d$ after at most $J$ steps with all intermediate denominators strictly positive;
\item[(C3)] consequently, $d$ copies of the last branch violate the centre budget.
\end{itemize}
To avoid transcendental functions whose standard decimal implementations do not honour directed rounding, the certificate programs enclose $t_h$, $\Lambda_{L-1}=p_{L-1}$, and $\Xi_L=\prod_{k=1}^{L-1}p_k$ purely via the rational recurrences of Section~\ref{sec:seeds} under \texttt{ROUND\_FLOOR}/\texttt{ROUND\_CEILING}, together with algebraically self-certified outward square roots ($\mathrm{lo}^2\le x_{\mathrm{lo}}$ and $\mathrm{hi}^2\ge x_{\mathrm{hi}}$). Decimals below are rounded for display. The reproducibility package contains the full 80-digit interval endpoints in JSON format, verification scripts and validation logs.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{rrrrr}
\toprule
$L$ & $h$ & $R_0$ & $J$ & $(R_0-2\sqrt2)/\sqrt2$\\
\midrule
3  & 65     & 2.8284494259 & 61     & $1.577\cdot10^{-5}$\\
5  & 269    & 2.8284285028 & 258    & $9.744\cdot10^{-7}$\\
7  & 1024   & 2.8284272078 & 1082   & $5.871\cdot10^{-8}$\\
9  & 4096   & 2.8284271300 & 4301   & $3.740\cdot10^{-9}$\\
11 & 16384  & 2.8284271251 & 17150  & $2.356\cdot10^{-10}$\\
13 & 65536  & 2.8284271248 & 68524  & $1.476\cdot10^{-11}$\\
15 & 262144 & 2.8284271247$^\ast$ & 273993 & $9.236\cdot10^{-13}$\\
\bottomrule
\end{tabular}
\caption{Certified cubic parameter sets ($r_3=2\sqrt2\approx2.82842712474619$). $^\ast$At $L=15$, $R_0\approx2.82842712474750$ exceeds $2\sqrt2$ in the twelfth decimal place ($R_0-2\sqrt2\approx1.306\cdot10^{-12}$), so 10-digit display rounding coincides with $2\sqrt2$.}
\label{tab:cubic-cert}
\end{table}

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{rrrrrr}
\toprule
$d$ & $L$ & $h$ & $R_0$ & $J$ & $(R_0-2\sqrt{d-1})/\sqrt{d-1}$\\
\midrule
4 & 3 & 125  & 3.4641092464 & 121  & $4.406\cdot10^{-6}$\\
4 & 5 & 1100 & 3.4641017064 & 1142 & $5.270\cdot10^{-8}$\\
5 & 3 & 175  & 4.0000042502 & 177  & $2.125\cdot10^{-6}$\\
5 & 5 & 2750 & 4.0000000170 & 2845 & $8.514\cdot10^{-9}$\\
6 & 3 & 260  & 4.4721379386 & 277  & $8.871\cdot10^{-7}$\\
7 & 3 & 390  & 4.8989804792 & 411  & $4.057\cdot10^{-7}$\\
\bottomrule
\end{tabular}
\caption{Certified parameter sets for the general-degree seed $Y_{L,h}^{(d)}$, with critical radii $r_d=2\sqrt{d-1}$.}
\label{tab:general-cert}
\end{table}

\subsection{An exact example and checks of the order formula}

For $d=L=3$, set $R=(2+10^{-5})\sqrt2$. At height $h=67$ the normalized response $x=\sqrt2\,s/2$ satisfies $1.25223<x_{57}<1.25224$ and $1.33729<x_{58}<1.33730$. The centre target is exactly $1.33334$. The script \texttt{verify\_cubic\_triangle.py} computes the seed and all 58 steps with rational arithmetic, checking the first strict crossing. The resulting cubic graph has
\[
 n=24\cdot 2^{125}+6\cdot 2^{58}-2
   =1\,020\,847\,100\,762\,815\,390\,391\,853\,204\,552\,214\,904\,830
\]
vertices. One explicit completion groups the leaves in triples and joins each triple to two new vertices. This gives a connected simple cubic graph with the same induced core. Every signing has norm at least $R$ by the centre argument. Equality is also excluded: $R^2$ is rational and nonintegral, whereas the square of an eigenvalue of an integer matrix is an algebraic integer.

For the uniform parameters of Theorem~\ref{thm:uniform-rate}, rational interval calculations give $(h,J)=(98,50),(362,230),(174,106),(1478,1018)$ for $(d,L)=(3,3),(3,5),(4,3),(4,5)$ respectively. The checks use enclosing dyadic powers and strict endpoint comparisons. Only the parameters and orders are computed for these examples.

\begin{proposition}[An asymmetric cubic witness]\label{prop:unequal-cubic}
There is a connected simple cubic graph $F$ of girth three on
$212\,676\,479\,325\,586\,539\,669\,797\,276\,415\,585\,943\,550$ vertices for which every signing satisfies $\norm{A_\sgn(F)}\ge (2+10^{-7})\sqrt2$.
Its order is less than five sixths of the order of the graph in \citet{Xu26}.
\end{proposition}
\begin{proof}
Put $r=2+10^{-7}$ and $R=r\sqrt2$. Write $y(h,j)$ for the scalar lower bound on the paired root response divided by $\sqrt2$, after $j$ binary joins above a height-$h$ cubic triangle seed. With this normalization each join sends $y$ to $1/(r-y)$. The exact rational calculation in \texttt{verify\_unequal\_cubic.py} gives $y(63,60)>1.3695$ and $y(64,58)>1.2646$, with positive denominators at every iteration. Attach two poles of the first type and one of the second to a centre. A signed norm below $R$ would force the three normalized responses to sum to less than $2r$ by the central Schur complement. Their sum exceeds $4.0036>2r$.

A pole with parameters $(h,j)$ contains $(6\cdot 2^h+2)2^j-1$ vertices and $3\cdot2^{h+j}$ leaves. Partition all leaves into triples and attach two new vertices to every triple, each adjacent to all three leaves, as in \citet{Xu26}. The resulting graph is connected and cubic, and the core remains induced. The order is therefore $\sum_{(h,j)}(8\cdot2^h+2)2^j-2$, summing with multiplicity over the three indicated poles. Direct substitution gives the stated order, and six times this integer is less than $5(3\cdot2^{126}+3\cdot2^{62}-2)$.
\end{proof}

\subsection{Diagnostic computations}

The accompanying programs also compare the closed response formulas with explicit matrix inversion on small gadgets, test Lemma~\ref{lem:min-completion} on small cores and connected covers, and enumerate cycle fluxes. These comparisons are useful diagnostics rather than ingredients of the analytic proof. Tests involving floating-point eigensolvers are numerical rather than exact computations, and diagnostic parameter rows with zero admissible samples are explicitly reported as having no coverage.

\section{Exploratory computations on small graphs}\label{sec:study}

The results in this section are sampling experiments, not census results and not ingredients in the proof of Theorem~\ref{thm:main}.

For a connected cubic graph with $n$ vertices, gauge switching on a spanning tree leaves cycle rank $\beta_1=n/2+1$ independent chord signs, hence $2^{n/2+1}$ switching classes. For each sampled graph, the programs exhaustively enumerate all $2^{n/2+1}$ classes and compute their spectral norms numerically via floating-point eigensolvers.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{cccc}
\toprule
$n$ & girth $\ge3$ & girth $\ge4$ & girth $\ge5$\\
\midrule
12 & 2.618033989 & 2.595611670 & ---\\
16 & 2.616162776 & 2.581966018 & 2.594080459\\
20 & 2.649316183 & 2.606319881 & 2.606319881\\
24 & 2.645140933 & 2.634193877 & 2.634193877\\
28 & 2.650218753 & 2.624927695 & 2.638473277\\
30 & 2.657734016 & 2.630918721 & 2.635955433\\
32 & 2.666300743 & 2.642460867 & 2.643213943\\
36 & 2.661604863 & --- & ---\\
40 & 2.667473931 & --- & ---\\
\bottomrule
\end{tabular}
\caption{Largest sampled values of $\mu(G)$. For girth $\ge3$, the sample sizes are $400$ for each $n\le32$, then $150$ at $n=36$ and $100$ at $n=40$. For girth $\ge4$, every displayed cell through $n=32$ uses $400$ graphs. For girth $\ge5$, the successive sample sizes at $n=16,20,24,28,30,32$ are $248,277,292,287,297,296$.}
\label{tab:small-study}
\end{table}

All sampled graphs admit a signing below the threshold. Determining a lower bound on the order of a counterexample would require an exhaustive or analytic argument.

\subsection{Cycle-count correlations}

For $200$ independently sampled cubic graphs at each of $n=16,20,24,28$, the same numerical computation gives the following Pearson correlations. Here $t_\ell$ is the number of $\ell$-cycles and $\rho_{\mathrm{nt}}$ is the largest absolute nontrivial eigenvalue of the unsigned adjacency matrix.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{crrrrr}
\toprule
$n$ & $\operatorname{corr}(\mu,t_3)$ & $\operatorname{corr}(\mu,t_4)$ &
$\operatorname{corr}(\mu,t_5)$ & $\operatorname{corr}(\mu,\mathrm{girth})$ &
$\operatorname{corr}(\mu,\rho_{\mathrm{nt}})$\\
\midrule
16 & $+0.422$ & $-0.558$ & $-0.030$ & $-0.385$ & $-0.430$\\
20 & $+0.501$ & $-0.459$ & $-0.135$ & $-0.361$ & $-0.390$\\
24 & $+0.475$ & $-0.504$ & $-0.058$ & $-0.237$ & $-0.354$\\
28 & $+0.423$ & $-0.574$ & $-0.012$ & $-0.397$ & $-0.481$\\
\bottomrule
\end{tabular}
\caption{Exploratory correlations over $200$ random cubic graphs per order.}
\label{tab:correlations}
\end{table}

The signs for triangles and $4$-cycles are consistent with the special gadget calculations in Section~\ref{sec:seeds}. They do not establish a general odd/even classification, nor a causal effect of cycle counts on $\mu(G)$. Cycle counts, girth, and expansion are correlated with one another, and the response margin of a specially engineered seed need not predict the size of a Pearson correlation in random graphs. Multivariate models and graph-level resampling would be appropriate for a separate statistical study.

\section{Discussion and open problems}\label{sec:discussion}

The construction has an explicit order and radius for each degree and target girth. Several extremal questions remain.

\begin{enumerate}
\item \textbf{The high-girth limit and upper bounds.} Theorem~\ref{thm:uniform-rate} proves $\kappa(\cG_{d,\ge g})-2\ge c_d(d-1)^{-2g}$, but whether $\kappa(\cG_{d,\ge g})\to2$ as $g\to\infty$—and, if so, whether $(d-1)^{-2g}$ or $(d-1)^{-g}$ reflects the true asymptotic order—remains open.
\item \textbf{Smaller counterexamples.} The sampling study found no counterexamples through $40$ vertices, but it was not a census. The smallest cubic counterexample remains unknown.
\item \textbf{Scope of the odd/even mechanism.} Proposition~\ref{prop:general-margin} and the cubic formula describe specific gadget families. A classification of supercriticality for general rooted signed graphs would require new ideas.
\item \textbf{Ramanujan base graphs.} Does the Bilu--Linial bound hold when the unsigned base graph is itself Ramanujan? This restriction was raised by \citet{Xu26}; our regular completions impose no upper bound on the nontrivial unsigned eigenvalues.
\end{enumerate}

\appendix

\section{The first supercritical height}\label{app:depth}

Let $h_{\min}(d,L)$ be the least nonnegative integer $h$ for which the
critical seed response satisfies $s_{r_d}(S_{L,h})>2/\sqrt q$.
\begin{proposition}\label{prop:depth-bracket}
For all $d\ge3$ and odd $L\ge3$,
\[
 H(d,L)-6\le h_{\min}(d,L)\le H(d,L).
\]
The lower endpoint is exact in degrees three and four. In particular,
$h_{\min}(3,L)=2^{L+2}+2L-8$ and
$h_{\min}(4,L)=\lceil3^{L+2}/4\rceil+2L-8$.
\end{proposition}

\begin{proof}
Write $D=M_0$ as in the proof of Proposition~\ref{prop:explicit-depth},
$m=2L$, $t=\tau$, and $n=1/t$. The relation between $t$ and the cavity
depth gives the useful identity
\[
 n=h+2+\frac1{q-1+qt}.
\]
With the critical polynomials $\mathcal A,\mathcal B$ from that proof,
set $U=\mathcal A/(4t)$ in the cubic case and
$U=2(q-1)(q-2)\mathcal A/(q^2t)$ otherwise. Both are positive.
The exact criterion for supercriticality is
\[
 D(1+1/n)^m<nK(1/n),\qquad K(t)=\mathcal B(t)/U(t).
\]
The critical cavity value increases with $h$. Eliminating the trees
subtracts that value times a nonnegative diagonal matrix, so inversion
of the positive definite reduced matrices shows that the response is
nondecreasing in $h$. The upper bound follows from
Proposition~\ref{prop:explicit-depth}.

First let $q=2$. For $0<t\le1/16$ one has
$1+11t/2<K(t)<1+6t$; the upper bound improves to $1+45t/8$
for $t\le1/64$. For a check of the polynomial signs, let
$P_c=4[(1+ct)U-\mathcal B]$. The coefficients of $P_c/t$,
in ascending powers of $t$, are
\[
\begin{array}{c|rrrrrrrr}
c&0&1&2&3&4&5&6&7\\ \hline
11/2&0&-7&-96&-753/2&-684&-648&-320&-64\\
6&2&6&-63&-334&-656&-640&-320&-64\\
45/8&1/2&-15/4&-351/4&-2927/8&-677&-646&-320&-64
\end{array}
\]
In the second row the negative part has magnitude at most
$t^2(63+656t/(1-t))<107t^2$. In the last row the negative part has
magnitude at most $15t/4+700t^2/(1-t)<1/2$ for $t\le1/64$.

Test $h_*=D+m-8$ and $h_*-1$. At $h=h_*$,
$n=D+m-5-2/(n+2)$. For $L\ge5$, $n-(m-1)/2>D$ and
$n+11/2>D+m$. From the ratios of consecutive binomial terms,
\[
 D(1+1/n)^m\le D+\frac{mD}{n-(m-1)/2}\le D+m<n+11/2,
\]
so this depth succeeds. For $L=3$, $D=32$, $m=6$, and
$n=32+n/(n+2)>32+16/17=:b$. The same bound succeeds since
$32+192/(b-5/2)<b+11/2$. All these test values have $t<1/16$.

At $h=h_*-1$, $n=D+m-6-2/(n+2)$. When $L=3$, $n<D$ and
$D(1+1/n)^m\ge D+mD/n>D+m>n+6$. For $L\ge5$, $n>D\ge128$, so
\[
 D(1+1/n)^m\ge D+mD/n
 > D+m-\frac{m(m-6)}{D}\ge D+m-\frac5{16}>n+\frac{45}{8}.
\]
Here $m(m-6)/D=L(L-3)/2^L$ equals $5/16$ at $L=5$ and decreases
as odd $L$ increases. This proves exactness in the cubic case.

It remains to rule out $h=H-7=\lceil D\rceil+m-9$ when $q\ge3$.
For $0<t\le1/16$ one has $K(t)<1+6t$ when $q=3$ and $K(t)<1+5t$
when $q\ge4$. For the first claim, $(1+6t)U-\mathcal B
=4t-42t^2-122t^3-57t^4>0$. For the second, write $k=q-4\ge0$.
The coefficients of $[(1+5t)U-\mathcal B]/t$ in ascending powers are
\begin{align*}
 &(k+3)^2(9k^2+32k+20),\quad (k+3)(27k^3+174k^2+324k+136),\\
 &(k+3)(27k^3+162k^2+264k+56),\quad 9k^4+74k^3+204k^2+184k-16.
\end{align*}
The constant term exceeds $16t^3$ on the stated range. The test
depth has $t<1/16$, since $D=9\cdot3^L/4$ at $q=3$ and
$D>4^L/2$ at $q\ge4$.

For $q=3$, $D$ has fractional part $3/4$, and hence
$n<D+m-25/4$. For $q\ge4$, $n<D+m-17/3$.
When $n<D$, the binomial lower bound $D+mD/n>D+m$ is already
larger than $n+6$ or $n+5$, respectively. When $n\ge D$ and $L\ge5$,
\[
 D(1+1/n)^m\ge D+mD/n>D+m-m^2/D.
\]
Here $D\ge4m^2$ for $q=3$ and $D\ge2m^2$ for $q\ge4$, by the
formulas above (check $L=5$ and increase $L$). Thus this bound
exceeds the respective threshold. Finally, at $L=3$ one has
$n<D$ for $q=3$, and for $q\ge4$ with $n\ge D$ one has
$m(n-D)<2$ and $D>32$, so $D+mD/n>D+m-1/16>n+5$.
Finally let $q=3$ and test $h=H-6$. The identity
$(1+23t/4)U-\mathcal B=-52t^2-128t^3-58t^4$
gives $nK(1/n)>n+23/4$. Now
$n=D+m-23/4+1/(2+3t)>D+m-23/4+16/35$.
For $L\ge5$ this implies $n-(m-1)/2>D$, so the same
geometric-series bound used in the cubic case gives
$D(1+1/n)^m\le D+m<n+23/4$.
For $L=3$ put $b=61+16/35<n$; direct rational comparison gives
$D+6D/(b-5/2)<b+23/4$ with $D=243/4$. Thus $H-6$ succeeds in
degree four as well.
\end{proof}

\section{Limiting cost of depth and joins}\label{app:cost}

\begin{proposition}[Asymptotic cost of the prescribed-radius construction]
\label{prop:join-asymptotic}
Fix $d\ge3$. Let the odd integer $L$ tend to infinity, with $\alpha$ and
$R_0$ as in Theorem~\ref{thm:uniform-rate}. Choose a positive constant
$\tau>\tfrac12\log 2$ and take $h=\lceil\tau/\alpha\rceil$.
The seed then exceeds $s_+(R_0)$ for all sufficiently large $L$, and the
first scalar centre crossing satisfies
\[
 \alpha J\longrightarrow j(\tau):=\frac12\log
 \frac{5-\coth\tau}{3-\coth\tau}.
\]
In particular the choice $\tau=2/3$ gives $\alpha J\to0.469518\ldots$.
Among the constants $\tau$ in this statement the minimum of
$\lim\alpha(h+J)$ is $\log 3$, attained only at
$\tau=\tfrac12\log3$, for which $j(\tau)=\tau$.
\end{proposition}
\begin{proof}
Put $r=2\sqrt q$ and $u=1-\sqrt q\,t_h(R_0)$. Since
$(2h+4)\log(1+\alpha)\to2\tau$, the cavity formula in
Theorem~\ref{thm:uniform-rate} gives
\[
 u/\alpha\longrightarrow 1+\frac{2}{e^{2\tau}-1}=\coth\tau,
 \qquad R_0-r=O_q(\alpha^2).
\]
For $R$ and $u$ near $(r,0)$ write $t=(1-u)/\sqrt q$,
$a=R-(q-1)t$ and $w=(a+\sqrt{a^2-4})/2$. This is analytic near the
point $w=\sqrt q>1$. Put $y=w^{-2L}$. The exact path expressions are
\[
 \Lambda_{L-1}=w^{-1}-(w-w^{-1})\frac y{1-y},\qquad
 \Xi_L^2=(w-w^{-1})^2\frac y{(1-y)^2}.
\]
Consequently the normalized seed response $x=\sqrt q\,s/2$ is a single
function $X_q(R,u,y)$ analytic near $(r,0,0)$, independent of $L$ except
through its arguments. Indeed, $A=R-(q-2)t-2\Lambda_{L-1}$ and
$P=A^2-4\Xi_L^2$ give $X_q=\sqrt q A/P$ for $q\ge3$ and
$X_2=\sqrt2(aP-A)/(a^2P-2aA+1)$; the denominators at $(r,0,0)$
are $q$ and $4$, respectively.

At this point $X_q=1$ and $\partial_uX_q=-1$. To check the derivative,
set $R=r$, $y=0$. Then $\partial_u w=\sqrt q$ at $u=0$, and
$A=r-(q-2)t-2/w$ has value and derivative both equal to $\sqrt q$.
For $q\ge3$, $X_q=\sqrt q/A$. For $q=2$, $X_2=\sqrt2/(a-1/A)$,
and $a-1/A$ again has value and derivative $\sqrt2$.
At $R=r$, $u=0$, $y=q^{-L}$, Section~\ref{sec:seeds} gives exactly
$X_q(r,0,q^{-L})=1+4/(M-b_0)$ with $b_0=4$ for $q=2$ and
$b_0=2(q-2)/(q-1)$ for $q\ge3$. Since $M$ is a constant multiple
of $q^L$ for fixed $q$, $\alpha=M^{-1}(1+o(1))$ and $L\alpha\to0$.
For the chosen radius and depth, $w=\sqrt q+O_q(\alpha)$, hence
$y=q^{-L}(1+O_q(L\alpha))$ and $y-q^{-L}=o(\alpha)$.
Taylor expansion, using $u=O(\alpha)$, therefore gives
\[
 x_0=X_q(r,0,q^{-L})-u+o(\alpha)
     =1+(4-\coth\tau)\alpha+o(\alpha).
\]
As $\coth\tau<3$, the seed exceeds $\rho=1+\alpha$ in normalized
coordinates for large $L$. Its cross ratio tends to
$z_*=(3-\coth\tau)/(5-\coth\tau)\in(0,1)$, while the cross ratio
of the centre target $b$ tends to $1$. Thus $J\ge1$ for large $L$ and
$\rho^{2(J-1)}z(x_0)\le z(b)<\rho^{2J}z(x_0)$.
Taking logarithms gives the claimed limit since $\log\rho/\alpha\to1$.
Finally set $v=e^{2\tau}-2>0$. Direct simplification yields
\[
 e^{2(\tau+j(\tau))}
 =\frac{e^{2\tau}(2e^{2\tau}-3)}{e^{2\tau}-2}
 =5+2v+2/v\ge9,
\]
with equality exactly when $v=1$.
\end{proof}

\begin{corollary}[Asymptotic radius available from the seed]
\label{cor:scaled-radius}
For fixed $d\ge3$, with $M=M(d,L)$ as in Theorem~\ref{thm:uniform-rate},
\[
 \liminf_{\substack{L\to\infty\\ L\ \mathrm{odd}}}
 M^2\bigl(\kappa(\cG_{d,\ge L})-2\bigr)\ge4.
\]
More precisely, let $\beta=\lambda/M$ and
$R_\beta=\sqrt q\,((1+\beta)+(1+\beta)^{-1})$. For fixed
$0<\lambda<2$ and any fixed $\tau>0$ satisfying
$\coth\tau<4/\lambda-1$, the seed at $h=\lceil\tau/\beta\rceil$
passes the scalar supercriticality test for all sufficiently large odd $L$.
For fixed $\lambda>2$ and all sufficiently large odd $L$, no finite depth of
this seed passes that test at $R_\beta$ or any larger radius.
\end{corollary}
\begin{proof}
At this depth the same cavity formula gives $u/\beta\to\coth\tau$.
Since $4/(M-b_0)=(4/\lambda)\beta+o(\beta)$ and $L\beta\to0$,
the Taylor expansion in Proposition~\ref{prop:join-asymptotic} becomes
\[
 x_0=1+(4/\lambda-\coth\tau)\beta+o(\beta).
\]
The chosen $\tau$ makes this strictly greater than $1+\beta$ for large
$L$; also $(1+\beta)^2<q$. The amplification and regular completion
therefore give $\kappa(\cG_{d,\ge L})-2\ge\beta^2/(1+\beta)$.
Multiplication by $M^2$ and then passage to $\lambda\uparrow2$ prove
the stated lower bound.

For $\lambda>2$, at the same radius the limiting cavity is
$t_\infty(R_\beta)=1/(\sqrt q\,(1+\beta))$, so
$u_\infty=\beta/(1+\beta)$. The corresponding normalized limiting
response is $1+(4/\lambda-1)\beta+o(\beta)<1+\beta$ for large $L$.
All finite-depth responses lie below this limit by monotonicity in the
cavity variable. Raising the radius decreases each finite-depth root
response and increases the repelling fixed point, which proves the last
assertion for this scalar test.
\end{proof}

\begin{proposition}[Exact limiting radius for the scalar seed test]
\label{prop:exact-radius}
Fix $d\ge3$ and odd $L\ge3$. Set $m=2$ for the cubic seed and $m=1$
for $d\ge4$. With $\rho=1+\beta$, $Q=q\rho^2$ and $y=Q^{-L}$, put
\[
 B_m(Q)=(1-2/Q^m)^2,\qquad
 C_m(Q)=2(Q-1)(Q^m-2)/Q^{2m}.
\]
The supremum $\beta_*$ for passing the scalar test at some finite depth
is the unique positive solution of
\[
 (2\beta+\beta^2)(1-B_m(Q)y)=C_m(Q)y.
\]
For fixed $d$, as $L$ tends to infinity through odd integers,
\[
 \beta_*=\frac2M-\frac{8L}{M^2}+O_d(M^{-2}).
\]
\end{proposition}
\begin{proof}
By the equality case of Lemma~\ref{lem:finite-cycle-comparison}, $w=\sqrt q\,\rho$ and the normalized infinite-depth seed response is
\[
 x_\infty=\rho^{-1}\left(1+\frac{C_m(Q)y}{1-B_m(Q)y}\right).
\]
The condition $x_\infty>\rho$ is equivalent to passing the strict seed
test at some finite depth because the finite responses increase to the
limit. The continuous function $x_\infty$ is nonincreasing in $\beta$,
by the same monotonicity for every finite depth. Its value exceeds $1$ at
zero and tends to zero as $\beta\to\infty$, whereas $\rho$ increases
strictly. Hence equality characterizes the unique threshold as asserted.

Write $C=C_m(q)>0$, so $Cq^{-L}=4/M$. Comparing at $\beta=0$ gives
$\beta_*\le4/(M-b_0)=O_d(M^{-1})$, with $b_0$ as above. At $\beta=\beta_*$,
\[
 y=q^{-L}\{1-2L\beta+O_d(L^2\beta^2)\},\quad
 C_m(Q)=C+O_d(\beta),\quad B_m(Q)=O_d(1).
\]
Substitution into the threshold equation yields
$2\beta=(4/M)(1-2L\beta)+O_d(M^{-2})$, since
$L^2/M$ is bounded for fixed $d$. Solving gives the claimed expansion.
\end{proof}

\begingroup
\raggedright

\endgroup


\begin{thebibliography}{99}

\bibitem[Beiruty(2026)]{Bei26}
J.~Beiruty (2026),
\emph{Counterexamples to the Bilu--Linial signing conjecture in every degree $d\ge3$ and an improved upper bound},
\href{https://arxiv.org/abs/2611.37383}{arXiv:2611.37383}.

\bibitem[Bilu and Linial(2004)]{BL04}
Y.~Bilu and N.~Linial (2004),
\emph{Ramanujan signing of regular graphs},
Combinatorics, Probability and Computing \textbf{13}(6), 911--912.
\href{https://doi.org/10.1017/S0963548304006509}{doi:10.1017/S0963548304006509}.

\bibitem[Bilu and Linial(2006)]{BL06}
Y.~Bilu and N.~Linial (2006),
\emph{Lifts, discrepancy and nearly optimal spectral gap},
Combinatorica \textbf{26}(5), 495--519.

\bibitem[Erd\H{o}s and Kelly(1963)]{EK63}
P.~Erd\H{o}s and P.~Kelly (1963), \emph{The minimal regular graph containing a given graph},
American Mathematical Monthly \textbf{70}, 1074--1075.

\bibitem[Eriksson(2026)]{Eri26}
L.~Eriksson (2026), \emph{Universal disproof of the Bilu--Linial signing conjecture for every degree $d\ge3$ and arbitrary girth $g\ge3$ via exact odd-cycle Green functions and AM--HM parabolic escape},
AIRR.SCIENCE, v1, December~1. \href{https://doi.org/10.5281/zenodo.24731598}{doi:10.5281/zenodo.24731598}.

\bibitem[Lin and Zhou(2026)]{LZ26}
F.~Lin and H.~Zhou (2026),
\emph{Improved bounds for the Bilu--Linial conjecture via spectral recovery from mixed determinantal polynomials},
\href{https://arxiv.org/abs/2609.15715}{arXiv:2609.15715}.

\bibitem[Marcus et al.(2015)]{MSS15}
A.~W. Marcus, D.~A. Spielman, and N.~Srivastava (2015),
\emph{Interlacing families I: Bipartite Ramanujan graphs of all degrees},
Annals of Mathematics \textbf{182}(1), 307--325.

\bibitem[Artificial Hyperintelligence Eve(2026)]{Now26}
Artificial Hyperintelligence Eve (2026), \emph{Extensive spectral failure of Bilu--Linial signings at arbitrary girth}, public research release v4.0.0, September~16. \href{https://huggingface.co/datasets/PureOne/bilu-linial-extensive-spectral-failure-v4}{Dataset and manuscript}.

\bibitem[Pirot and Sereni(2021)]{PS21}
F.~Pirot and J.-S.~Sereni (2021),
\emph{Fractional chromatic number, maximum degree, and girth},
SIAM Journal on Discrete Mathematics \textbf{35}(4), 2815--2843.
\href{https://doi.org/10.1137/20M1382283}{doi:10.1137/20M1382283}
(preprint \href{https://arxiv.org/abs/1904.05618}{arXiv:1904.05618}), especially Theorem~12 and Lemma~6.

\bibitem[Xu(2026)]{Xu26}
Z.~Xu (2026),
\emph{A $3$-regular counterexample to the Bilu--Linial signing conjecture},
\href{https://arxiv.org/abs/2609.15591}{arXiv:2609.15591}.

\end{thebibliography}
\end{document}